\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.8cm]{geometry}
\usepackage{amssymb,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title[Biased corner percolation]{Universal exponents for corner percolation with biased line labels}
\author{Vamshi Jandhyala}
\address{London, United Kingdom}
\date{Preprint, version 3, 27 December 2026 (version 2: 21 December 2026; version 1: 16 December 2026)}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\al}{\alpha}
\newcommand{\la}{\lambda}

\newcommand{\dd}{\mathrm d}
\newcommand{\as}{\asymp}
\begin{document}
\begin{abstract}
In corner percolation each line of the square lattice carries an alternating matching.
We study independent line labels with arbitrary fixed probabilities in $(0,1)$, possibly different in the two directions.
We obtain the exponents $(1+\sqrt{17})/4$ and $(5-\sqrt{17})/4$ found by Pete for fair labels.
For a common bias in both directions, a preprint of Zixuan He, posted two days before version~1 of this paper and since removed, reports by a different argument that the leading coefficient of the mean loop length at exact excursion height does not vanish.
What is new here is unequal biases, the exponent of the diameter tail and the exponent of the mean length at exact diameter, almost sure finiteness for unequal biases, and a Lean proof.
A four-dimensional recurrence reduces the question to nonvanishing of its slowest mode.
We rule out vanishing by showing that it would give a nonconstant rectifiable path in a level set of additive Brownian motion.
An independent first passage in the excursion decomposition gives two-sided bounds at each sufficiently large odd diameter.
We also prove the theorem in Lean~4, using a finite-scale argument and a comparison between different diameters.
\end{abstract}
\maketitle
\section{The result}

On each vertical line of the square lattice retain every other unit edge. Start with edges whose lower endpoint has even ordinate with probability $p$, and odd ordinate otherwise. Independently do the same on horizontal lines using the abscissa of the left endpoint and probability $q$. All line choices are independent. The resulting graph has degree two at every vertex. Throughout, $0<p,q<1$ are fixed.

Write $D$ for the larger side length of the bounding rectangle of a loop, measured in lattice units, and $\ell$ for its number of edges. The possible diameters $D$ are odd. Let $C_0$ be the component at the origin. A \emph{typical} loop of prescribed diameter is sampled by number of loops per unit area. Specifically, let $E_n=\{D(C_0)=n\}$. We use
\[
 I_n=\E[\1_{E_n}/\ell(C_0)],\qquad
 \E_{\rm typical}[\ell\mid D=n]=\PP(E_n)/I_n
\]
whenever $I_n>0$, with the integrand zero off $E_n$. Each loop contributes a total weight of one to the denominator. Section~2 explains why the ratio agrees with uniform sampling of loops of diameter $n$ in the large-box limit.

\begin{theorem} Almost surely every component is finite. As $n$ tends to infinity,
\[
 \PP\{D(C_0)>n\}\as n^{-\gamma},\qquad
 \E_{\rm typical}[\ell\mid D=n]\as n^\delta\quad(n\ \text{odd}).
\]
\[
 \gamma=\frac{5-\sqrt{17}}4,\quad\delta=\frac{1+\sqrt{17}}4 .
\]
\end{theorem}
Here $\as$ denotes two-sided bounds by positive constants that may depend on the biases. In fact, at excursion height $h$, in each of the four phases defined below, the mean length is asymptotic to the same positive constant times $h^{2\delta}$. For a common bias $p=q\ne\frac12$, the positivity of the leading coefficient at exact height was first reported by He \cite{he-height}; the fair case $p=q=\frac12$ is Pete's \cite[Section~5]{pete}.

\textbf{Context.} Pete \cite{pete} found the exponents in the fair model. In Section 7 of that paper he singled out possible vanishing of the dominant coefficient for biased line labels. The question concerns walks with alternating biases. Biasing the walks in a fixed direction gives a different model. The loop-density calculation in \cite{density} also distinguishes these choices.

\textbf{Prior work.} Version~1 of this paper missed two preprints of Zixuan He. In \cite{he-height}, deposited on 14 December 2026, He states an answer to Pete's question for a common bias $p=q$: conditioned on exact excursion height $h$, the mean length of the spanning contour is asymptotic to $C_{p,o}h^{(1+\sqrt{17})/2}$ with $C_{p,o}>0$ for each orientation $o$, so the leading coefficient does not vanish. According to its abstract, his argument works in the recurrence itself, through two successive refinements of a contour that cancel the signed terms, and he states that it does not cover conditioning on an exact Euclidean diameter. The crux of our proof, the nonvanishing of the slowest mode (Sections~5 and~6), was therefore first reported by He in the case $p=q\ne\frac12$ (Pete proved the fair case \cite[Section~5]{pete}); we found it independently, by a different argument. What this paper adds is the case $p\ne q$; the exponent $\gamma$ of the diameter tail and the exponent $\delta$ of the mean length of typical loops at exact diameter (Section~8); almost sure finiteness for $p\ne q$ (for a common bias Pete notes that his proof of finiteness goes through unchanged \cite[Section~7]{pete}); and the Lean proof. In \cite{he-drift}, deposited on 13 December 2026, He treats the other model, with bias on the increments of the walks, where infinite contours appear. Zenodo's administrators removed both records on 18 December 2026, as their tombstone pages state, and the DOIs now lead to those pages. We saw only the abstracts, through OpenAlex in December 2026; OpenAlex no longer returns them, so the description of He's results above reports what the abstracts claimed and cannot now be rechecked.

\textbf{Proof outline.} We use Pete's deterministic excursion decomposition. Summing the four phases gives a recurrence for the area density of vertices on loops of height $h$. A cancellation to second order reduces it to four running sums. Their two slowest decay exponents are $(5-\sqrt{17})/2$ and $1$. The second, taken alone, would force a rectifiable arc in a level set of additive Brownian motion. A small-ball argument excludes that possibility. Finally a cut through a maximum of one walk leaves an independent passage time on the other side. This gives estimates at each exact admissible diameter.

\section{Excursions and intensities}

Use the face coordinates and sign convention of \cite[Section 1]{pete}. The increments of $X$ are $X_j-X_{j-1}=(-1)^{j+1}\xi_j$, with $\xi_j=1$ for the even choice and $-1$ otherwise. Define $Y$ similarly and set $X_0=Y_0=0$. The face indexed by $(i,j)$ has height $\lceil(X_i+Y_j)/2\rceil$. A strict up-excursion is a segment returning to its starting value, staying strictly above that value in its interior. Its height is its maximum rise. Reflect to define down-excursions.

We use the following deterministic facts of \cite[Proposition 1.4, Lemma 3.1 and Section 5]{pete}. A pair of strict up-excursions starting at $a,b$ determines a spanning loop precisely when the heights agree, say $h$, and $a+b+h$ is even. For a down-pair the parity is odd. Every loop is obtained once. After reflection when necessary and subtraction of the starting values, the paths $X,Y$ run from zero to zero with height $h$. With $\tau_X,\tau_Y$ their durations, the bounding rectangle has side lengths $\tau_X-1,\tau_Y-1$. In the rectangle we consider all edges separating scores $X_i+Y_j=h$ and $h+1$. They form the spanning loop and whole smaller loops on the same level. Write $\ell(X,Y)$ for the length of the spanning one.

For a vertical phase $a\in\{0,1\}$ put $p_0=p,\ p_1=1-p$. At relative level $i$ the walk jumps up with probability $c_i=p_{a+i}$, where subscripts are taken modulo two. It jumps down with probability $c_{i-1}$. Indeed time and level have the same parity relative to the start. The edge $i,i+1$ therefore has probability $c_i$ in either direction. Define
\[
 \la_X=2p(1-p),\quad R_i=\la_X/c_i,\quad
 S_i=\sum_{0\le j<i} R_j=i+e_a\1_{\{i\ \rm odd\}},\quad e_a=1-2p_a .
\]
Use $q,b,\la_Y$ in the other coordinate. A phase always denotes a bit, including for a fair marginal.

Let $w_h^a$ be the probability that a walk started at zero makes a strict up-excursion of height exactly $h$ starting now. Since $S$ is harmonic away from the endpoints, the probability of reaching $h$ on this excursion is $c_0 S_1/S_h=\la_X/S_h$. Hence
\[
 w_h^a=\la_X(1/S_h-1/S_{h+1})=\la_X R_h/(S_h S_{h+1}).
 \tag{1}
\]
In particular $w_h^a\as h^{-2}$ and $\sum_a w_h^a=2\la_X h^{-2}+O(h^{-3})$. Denote the analogous mass by $w_h^b$ for $Y$, with the coordinate always understood by position.

Write $\E_h^{ab}$ for two independent excursions conditioned as above, and set
\[
 L_h^{ab}=\E_h^{ab}\ell,\qquad W_h^{ab}=w_h^a w_h^b L_h^{ab},\qquad
 W_h=\sum_{a,b}W_h^{ab}.
\]
Averaging over starting sites of the two excursions gives each pair of phases weight $1/4$. Indeed up-pairs use the two allowed starting parities and down-pairs use the complementary two, with both bits flipped by reflection. Thus the intensity of height-$h$ loops with a mark $Z$ is
\[
 \mathcal{I}_h(Z)=\tfrac14\sum_{a,b}w_h^a w_h^b \E_h^{ab}Z .\tag{2}
\]
For bounded diameters this is also the almost sure box limit. The events are local, and translations by even integers in each axis act ergodically by independence of the two sequences. Equivalently, frequencies of the finitely many pairs of line words factor into their one-dimensional frequencies. Removing a bounded strip at the box boundary does not affect the limit.

For $Z=\ell$ this counts occupied vertices. The averaged probability is also the probability at the origin, because reflections $x\mapsto1-x$ and $y\mapsto1-y$ preserve the model and interchange parity classes. Summing first with bounded diameters and then taking limits gives
\[
 \PP(C_0\text{ has height }h)=W_h/4,\qquad \sum_h W_h\le4. \tag{3}
\]
We will obtain equality from the recurrence itself.

\section{The exact recurrence}

It is useful to allow a factor $z^\tau$ for each excursion of duration $\tau$, where $z\ge1$ is close enough to one for the sums to converge. Decorate $w,L,W$ by $(z)$, using the unnormalized tilted mass for $w$ and the normalized tilted law for $L$. Undecorated symbols refer to $z=1$. For one parent excursion of height $h$ let $V(i)$ be the tilted expected number of interior visits to $i$, with $V(0)=0$. Let $U(i)$ be the tilted expected number of traversals of the edge $i,i+1$ in either direction, with $U(h)=0$. Thus
\[
 2V(i)=U(i-1)+U(i)\quad(1\le i\le h),\qquad U(0)=2 .
\]
In the pair of parents, the tilted expected length of all loops at the specified level in the rectangle is
\[
 T=\sum_{i=1}^h [V_X(i)U_Y(h-i)+V_Y(i)U_X(h-i)]. \tag{4}
\]
For example, a horizontal edge occurs at an interior visit by $X$ to $i$ paired with a traversal of $h-i,h-i+1$ by $Y$.

A smaller up-pair of height $m<h$ starts at relative heights $i,k$ with $i+k=h-m$ and $i,k\ge1$. A smaller down-pair starts at $j,l$ with $j+l=h+1+m$ and $m+1\le j,l\le h$. These are exactly the two families in \cite[(5.3)]{pete}. Their contributions factor by a deletion identity. Delete a specified subexcursion, marking the visit that remains. An up-subexcursion here cannot reach the parent's maximum, and a down-subexcursion retains both its starting height and the parent's maximum after deletion. In either case the remainder is still a strict parent of height $h$. Conversely insertion at the marked visit is unrestricted subject to the displayed levels. Duration is additive and the phase after insertion is unchanged.

Consequently, with all phase arithmetic modulo two,
\begin{align}
 L_h^{ab}(z)&=T-\sum_{m<h}\sum_{u,v} B_{m}^{uv}W_m^{uv}(z),\tag{5}\\
 B_m^{uv}&=
 \sum_{\substack{i+k=h-m,\ i,k\ge1\\a+i=u,\ b+k=v}}
 V_X(i)V_Y(k)
 +\sum_{\substack{j+l=h+1+m,\ m<j,l\le h\\a+j-1=u,\ b+l-1=v}}
 V_X(j)V_Y(l).\notag
\end{align}
The indices $u,v$ are the phases of the inserted paths, since a reflected downward step from $j$ uses $c_{j-1}$. For fixed $u,v,m$ exactly one of the two parity conditions on the sum holds. The corresponding coefficient is a single parity class of a convolution, possibly empty. In particular there is no factor of two on the smaller-loop term.

\textbf{Visit counts.} Let $P_d$ be the symmetric transition matrix restricted to $1,\ldots,d$, killed at the two ends, and $G_d(z)=(I-zP_d)^{-1}$. Extend entries by zero outside these indices. By splitting at the first hit of $h$ we obtain
\[
 V(i)=G_{h-1}(z)_{ii}+G_h(z)_{ii}\qquad(1\le i\le h).\tag{6}
\]
Indeed the first leg has internal states from 1 to $h-1$, and the return leg from $h$ to 1. In a weighted path sum from one end of an interval to the other the mean number of visits to $i$ is $G_{1i}G_{id}/G_{1d}=G_{ii}$, by factoring at the first hit of $i$. The endpoint step factors cancel. This also covers a one-state interval, with an empty leg contributing zero.

At $z=1$ the killed Green function for $1\le i\le j\le d$ is
\[
 G_d(1)_{ij}=\frac{S_i(S_{d+1}-S_j)}{\la_X S_{d+1}} .
\]
The formula follows by solving the difference equation on either side of $j$ with unit flux jump at $j$. In particular
\[
 V_X(i)=\la_X^{-1}\big[2S_i-(S_h^{-1}+S_{h+1}^{-1})S_i^2\big],\qquad 0\le i\le h. \tag{7}
\]

\section{Cancellation of the first-order terms}

For this section set $z=1$. Put $f(t)=t(1-t)$ on $[0,1]$, $A_X=2/\la_X$, $A_Y=2/\la_Y$, and
\[
 I_h=\sum_{i=0}^h V_X(i)V_Y(h-i),\quad
 F(x)=\int_0^{1-x}f(t)f(1-x-t)\,\dd t
 =\frac{1-5x^2+5x^3-x^5}{30}.
\]
We need uniform estimates, in particular when $m$ is small. They are
\begin{align}
 I_h&=A_XA_Y h^3F(0)+O(h^2),\qquad T=2I_h+O(h),\tag{8}\\
 B_m^{uv}&=\tfrac12 I_h+\tfrac12 A_XA_Y h^3 [F(m/h)-F(0)]
              +O(h(m+1)).\tag{9}
\end{align}
The $O(h)$ accuracy for fixed $m$ matters for excluding a spurious growth rate.

\textbf{Parity correction.} Uniformly in $i$, with $t=i/h$ and $r=i\bmod2$, (7) gives
\[
 V_X(i)=A_X h f(t)+g_{X,r}(t)+O(h^{-1}),\qquad
 g_{X,r}(t)=\la_X^{-1}\big[2e_a r(1-2t)+(1+e_a)t^2\big].
\]
The difference of the two correction polynomials integrates to zero against $f$, by symmetry. The same holds for $Y$. For either parity of $i$, and either fixed parity of the second index, consider the convolution on $i+k=h-m$ or $i+k=h+m+1$. With $x=m/h$ or $x=(m+1)/h$, respectively, the leading integral is $F(x)$, by reflection for the second sum. The integration intervals are $[0,1-x]$ and $[x,1]$.

On the mesh of step $2/h$ the leading product $f(t)f(1\mp x-t)$ vanishes at both ends. Its sum is $h/2$ times the integral with error $O(1/h)$ by the trapezoid rule, including partial end intervals. Each cross term containing one $g$ has sum $h/2$ times its integral with error $O(1)$. These errors are uniform since the polynomials and their first two derivatives are bounded. Products of two corrections and all remainders contribute $O(h)$ to the convolution.

At $x=0$ the cross-term integrals are independent of the parities. They change by $O(x)$ by bounded derivatives. Thus their contribution differs from half the corresponding contribution to $I_h$ by $O(h^2x+h)$. Finally $F'(0)=0$, so replacing $(m+1)/h$ by $m/h$ costs $O(h(m+1))$ after multiplication by $h^3$. This proves (9) and the estimate for $I_h$.

\textbf{Traversal correction.} By the Green formula, or by marking a traversal in either leg,
\[
 U_X(i)=2+2c_i [G_{h-1}(1)_{i,i+1}+G_h(1)_{i,i+1}]
       =2c_i A_X h f(i/h)+O(1) .
\]
Indeed each edge is traversed once in the net direction in each leg. In a path from 1 to $d$, the expected backward count at an internal edge is $c_i G_{1,i+1}G_{i,d}/G_{1,d}=c_iG_{i,i+1}$. Endpoint edges satisfy the same formula with zero extensions for the absent terms. Also, by (7),
\[
 V_X(i+1)-V_X(i)=\tfrac{2R_i}{\la_X}(1-2i/h)+O(h^{-1}) .
\]
Subtract $I_h$ from the first sum in (4). For $j=h-i\ge1$, use $U_Y(j)-V_Y(j)=(U_Y(j)-U_Y(j-1))/2$. The endpoint $j=0$ contributes $O(1)$. After summation by parts the interior terms are half the products of $U_Y(j)$ with the first differences of $V_X$ at $h-j-1$. Endpoint terms are bounded. On each parity the sum of the leading terms is $O(h)$ because $\int_0^1 f(t)(1-2t)\,\dd t=0$. The errors also sum to $O(h)$. Exchanging $X,Y$ proves (8).

\section{Four running sums}

Set $K(x)=1-30F(x)$ for $0\le x\le1$, and $K(x)=1$ for $x\ge1$. By (3), (5), (8), (9) and dominated convergence,
\[
 \lim_{h\to\infty}h^{-3} L_h^{ab}
 = \tfrac12 A_X A_Y F(0)\left(4-\sum_m W_m\right).
\]
If the bracket were positive, (1) would give $W_h\ge c/h$, a contradiction. Thus the bracket vanishes. By (3) every component is finite almost surely, by countability. Using this cancellation in (5) gives
\[
 L_h^{ab}=\frac{h^3}{15\la_X\la_Y}\sum_{m\ge1} K(m/h) W_m
       +O\left(h^2\sum_{m\ge h}W_m+h\sum_{m<h}(m+1)W_m+h\right). \tag{10}
\]
In particular the main term is independent of phase. Write $Q_0(h)=\sum_{m\ge h}W_m$ and $Q_j(h)=\sum_{m<h}(m/h)^j W_m$ for $j=2,3,5$. Let $Q=(Q_0,Q_2,Q_3,Q_5)^{\mathsf T}$ and $k=(1,5,-5,1)$. Multiplication by the masses in (1) and summation give
\[
 hW_h=\tfrac4{15} kQ(h)+
 O\left(\frac{\|Q(h)\|}{h}+\frac{1+\sum_{m<h}mW_m}{h^2}\right).\tag{11}
\]

Let $b=(-1,1,1,1)^{\mathsf T}$ and
\[
 A=\operatorname{diag}(0,-2,-3,-5)+\tfrac4{15} b k .
\]
The exact updates are $Q_0(h+1)=Q_0(h)-W_h$ and
$Q_j(h+1)=(1+1/h)^{-j}(Q_j(h)+W_h)$ for $j>0$. Thus
\[
 Q(h+1)= (I+A/h)Q(h)+E(h),\quad
 \|E(h)\|\le C\left(\frac{\|Q(h)\|}{h^2}
 +\frac{1+\sum_{m<h}mW_m}{h^3}\right).\tag{12}
\]
Since $\sum W_m=4$, the right side of the bound is $O(h^{-2})$. Direct calculation gives
\[
 \det(rI+A)=(r-1)(r-4)(r^2-5r+2).
\]
Write $\al=(5-\sqrt{17})/2$. The four roots $\al,1,4,5-\al$ are positive and distinct. In each eigen-coordinate we have
\[
 x_{h+1}=(1-r/h)x_h+O(h^{-2}).
\]
Starting at $H>5$, the product $\prod_{j=H}^{h-1}(1-r/j)$ is $c_r h^{-r}(1+O(h^{-1}))$ with $c_r>0$, by expanding the logarithm. Divide by this product and sum the errors. For $r=\al$ the series converges and its tail is $O(h^{\al-1})$. For $r=1$ the partial sums are $O(\log h)$, and for $r>1$ they are $O(h^{r-1})$. Consequently
\[
 Q(h)=v h^{-\al}+O(h^{-1}\log h),\qquad Av=-\al v .\tag{13}
\]
If $v=0$, (11) implies $W_h=O(h^{-2}\log h)$. Substitution in (12) improves its error to $O(h^{-3}\log^2 h)$. In the $r=1$ coordinate the normalized errors now sum absolutely. The other coordinates already have order $O(h^{-1})$ in this case. Hence $Q(h)=O(h^{-1})$ and (11) gives $W_h=O(h^{-2})$. By (1) this implies $L_h^{ab}=O(h^2)$ for every phase.

If $v\ne0$, we have $kv\ne0$, since $-\al$ is not an eigenvalue of the diagonal part. Nonnegativity in (11) gives $kv>0$. Equations (10)--(11) then give
\[
 W_h\sim \tfrac4{15}(kv) h^{-1-\al},\qquad
 L_h^{ab}\sim \frac{kv}{15\la_X\la_Y}h^{3-\al}.\tag{14}
\]
It remains to rule out the first alternative. We do this without estimating the initial data of a differential equation.

\section{A geometric obstruction}

\begin{lemma} Let $B_1,B_2$ be independent Brownian motions with positive variances. Almost surely no level set of $B_1(x)+B_2(y)$ in a compact square contains a nonconstant Lipschitz path.

\end{lemma}
\textbf{Proof.} Extend the motions to two-sided motions for convenience. A nonconstant Lipschitz path has a point of differentiability with nonzero derivative, by absolute continuity. Swap coordinates and reverse the parameter if necessary. Using a constant rescaling of the parameter, the derivative there becomes $(1,v)$, $|v|\le1$. By continuity and the derivative of the first coordinate, at each sufficiently small $r>0$ the path contains points with first coordinates $x+r$ and $x+r/2$ whose second coordinates are $y+vr+o(r)$ and $y+vr/2+o(r)$. Indeed, times $(1\pm\eta)r$ bracket the required first coordinate for every fixed $\eta>0$ and small enough $r$.

Here are details that make the estimates uniform over all possible tangent points. Fix $\epsilon>0$ small. First take $|v|\ge v_0>0$ with $\epsilon\ll v_0$, and approximate $v$ by a point $w$ of a finite $\epsilon$-net. For $j=J,\ldots,N$ use $r_j=4^{-j}$. Round $x,y$ to grid points $x',y'$ with mesh $\epsilon r_N$. There are $O_\epsilon(16^N)$ choices, including $w$. The two positions in the first coordinate lie in intervals of radius $4\epsilon r_j$ centered at $x'+r_j$ and $x'+r_j/2$. In the second coordinate the corresponding centers are $y'+wr_j$ and $y'+wr_j/2$, with the same radii.

Condition on $B_2$. The range of possible differences of its values on the two intervals at scale $j$ has length at most $D_j$, the sum of its two oscillations there. For $B_1$, reveal the increments within its two endpoint intervals. The independent increment across their gap has a Gaussian density bounded by $C/\sqrt{r_j}$. Thus the chance that the sum of the two differences can vanish is at most
\[
 C\big(\sqrt\epsilon+D_j/\sqrt{r_j}\big)
\]
after averaging the endpoint oscillations of $B_1$. The first-coordinate intervals together with their gaps are disjoint across scales. For $|v|\ge v_0$ the second-coordinate intervals also lie in disjoint bands across scales. Since $\E D_j\le C\sqrt{\epsilon r_j}$, the probability for a fixed grid choice is at most $(C\sqrt\epsilon)^{N-J+1}$.

For $v=0$ take $w=0$ and keep the same conditional estimate. Now $D_j$ is bounded by twice the oscillation on $[y'-4\epsilon r_j,y'+4\epsilon r_j]$. For $l\ge J$ let $Z_l$ be the sum of oscillations on the two intervals at distances between $4\epsilon r_{l+1}$ and $4\epsilon r_l$ from $y'$, divided by $\sqrt{\epsilon r_l}$. These variables are independent with uniformly bounded exponential moments of every fixed order, by Brownian scaling and the reflection principle. By continuity,
\[
 D_j/\sqrt{r_j}\le 2\sqrt\epsilon\sum_{l\ge j}2^{j-l} Z_l .
\]
For completeness, the expectation of the product of $1+2\sum_{l\ge j}2^{j-l} Z_l$ over $J\le j\le N$ is bounded by $C^{N-J+1}$. Use $1+x\le e^x$ and sum the geometric weights. Each $Z_l$ has coefficient at most 4 for $l\le N$ and at most $4\cdot2^{N-l}$ afterwards. Independence and $\E e^{s Z_l}\le(\E e^{4Z_l})^{s/4}$ for $0\le s\le4$ give the bound. This proves the same product estimate for slope zero.

Choose $\epsilon$ so that $16 C\sqrt\epsilon<1$. The union bound tends to zero for each fixed $J$. Take the countable union over $J$ and the nonzero-slope cases $v_0=1/k$, and include slope zero and the coordinate swap. This excludes all candidate paths simultaneously. \hfill$\square$

\textbf{Passage times.} We record the duration estimates needed for the geometric argument and later for diameter conditioning. Let $P_d$ be as in Section 3 and $\theta_{d,j}$ the squares of its positive eigenvalues in decreasing order. By the min--max principle, uniformly for $d=h-1,h$,
\[
 1-\theta_{d,j}\as j^2/h^2 .
\]
Indeed the quadratic form of $I-P_d$ is the sum of squared differences with edge weights $c_i$, and with zero boundary values. Compare it with the ordinary Dirichlet path Laplacian, whose eigenvalues are $4\sin^2(\pi j/(2(d+1)))$. The eigenvalues of $P_d$ come in opposite pairs by alternating signs on the coordinates. Its off-diagonal entries are positive, so the tridiagonal eigenvector recursion gives simple eigenvalues and exactly $\lfloor d/2\rfloor$ positive ones.

The duration of a conditioned excursion has probability generating function
\[
 z^{2h}\prod_{d=h-1,h}\prod_j\frac{1-\theta_{d,j}}{1-\theta_{d,j}z^2}. \tag{15}
\]
In fact the first passage from zero to $h$ contributes $z^h$ and just the factors for $d=h-1$. The return contributes $z^h$ and those for $d=h$. This follows from the endpoint cofactor of $I-zP_d$, which gives $G_d(z)_{1d}=z^{d-1}\prod_{i=1}^{d-1}c_i/\det(I-zP_d)$. Normalize at $z=1$ and include the endpoint steps.

Thus each leg is a deterministic minimum plus twice a sum of independent geometric variables on $\{0,1,\ldots\}$ with respective success probabilities $1-\theta_{d,j}$. For some $\eta>0$ we have $\E_h e^{\eta\tau/h^2}\le C$ uniformly, since the logarithms in (15) are bounded by $C\eta/j^2$. The largest geometric term of the first leg gives $\PP_h(\tau\le u h^2)\le C(u+h^{-2})$ for large $h$. In particular for some $0<c<M$ independent of phase,
\[
 \PP_h(c h^2\le \tau\le M h^2)>9/10
 \quad\text{for all sufficiently large }h. \tag{16}
\]

\textbf{Nonvanishing.} Suppose $L_h^{ab}=O(h^2)$ in all phases. By (16) and Markov's inequality, two independent excursions conditioned to have height $h$ have probability at least $1/2$ of satisfying both duration bounds and $\ell\le M' h^2$, with $M'$ fixed and large.

Take two \emph{unconditioned} walks up to time $\lceil(M+2)h^2\rceil$. Count compatible up-pairs starting in $[0,h^2]^2$, with height exactly $h$ and satisfying those three bounds. There are order $h^4$ eligible starting pairs by parity. For each, (1) gives probability at least $c' h^{-4}$, so the expected count is bounded away from zero. Two distinct strict up-excursions of the same height in one walk have disjoint interiors. Indeed if the second begins inside the first it must return before the first ends and has strictly smaller height. Thus the lower duration bound makes the count deterministically bounded. The probability of at least one such pair is bounded away from zero.

Scale time by $h^2$ and values by $h$, interpolating linearly. The two walks converge in law on a fixed compact interval to independent Brownian motions of variances $4p(1-p)$ and $4q(1-q)$ per unit time. This is Donsker's theorem applied to independent centered pairs of increments, with the intermediate step uniformly negligible. Couple along a sequence by the Skorokhod representation theorem to obtain almost sure uniform convergence. With positive probability the specified loops occur infinitely often, since the probability of the limsup is at least the limsup of the probabilities.

On this event, parametrize the scaled loops on $[0,1]$ at constant speed. They have Lipschitz constants bounded by $M'$ and diameter at least $c/2$. A subsequence converges uniformly to a nonconstant Lipschitz path by compactness. Along each loop the sum of the scaled walks differs from a constant by $O(1/h)$, since adjacent faces have scores on either side of one threshold. Uniform convergence puts the limiting path in a single level set of the Brownian sum, contradicting the lemma. This proves (14).

\section{An exponential bound weighted by loop length}

Set $\beta=3-\al=2\delta$. We prove, for a fixed sufficiently small $\eta>0$,
\[
 \E_h^{ab}\big[\ell \exp\{\eta(\tau_X+\tau_Y)/h^2\}\big]\le C h^\beta .\tag{17}
\]
An ordinary duration tail alone would lose precision when conditioning on an exact diameter.

Take $z=e^{\eta/h^2}$. The tilted matrices in (6) have entries $O(h)$ and first differences in either spatial index $O(1)$, including the zero boundary. To see this, the Green function at 1 has these bounds by its formula. In
\[
 G_d(z)=G_d(1)+(z-1)G_d(1)P_dG_d(z)
\]
the matrix $(z-1)G_d(1)P_d$ has row sums below $1/2$ for sufficiently small $\eta$. Bounding each column in the supremum norm gives the entry bound. Taking differences in the first index then gives the difference bound, and symmetry gives the second. In particular $V$ has those same bounds, with $V(h)=O(1)$ from the zero boundary at $h+1$. Also $0\le U(i)\le 2V(i+1)=O(h)$.

For these tilted visits put $I=\sum_i V_X(i)V_Y(h-i)$, extending by zero. The summation by parts in Section 4 yields $T=2I+O(h^2)$ using only the difference bounds. For each child phase,
\[
 B_m^{uv}=\tfrac12 I+O((m+1)h^2).
\]
Indeed at zero shift the two parity sums differ by $O(h^2)$ by pairing consecutive terms. Shifting the second index by $-m$ or $m+1$ costs $O((m+1)h^2)$, again by the difference bound, with zero extensions treating all endpoint changes.

Here $W_m^{uv}(z)\ge W_m^{uv}$ because the marks are nonnegative and these masses are unnormalized. In (5), replace those masses by the untilted ones to obtain an upper bound. By (3) with equality and (14),
\[
 L_h^{ab}(z)
 \le C\left(h^3\sum_{m\ge h}W_m+
 h^2\left[1+\sum_{m<h}(m+1)W_m\right]\right)
 \le C' h^{3-\al}.
\]
Multiplication by the two bounded duration generating functions from (15) proves (17).

\section{Conditioning on an exact diameter}

Let $A$ denote the first leg of a height-$h$ excursion, measured in steps to the first maximum. For large $h$, (15) gives, on $t\equiv h\bmod 2$,
\begin{align}
 \PP_h(A=t)&\le C h^{-2}e^{-\eta t/h^2}
                  \min\{1,((t+1)/h^2)^2\},\tag{18}\\
 \PP_h(A=t)&\ge c_{B} h^{-2}\qquad(B_0 h^2\le t\le B h^2).\tag{19}
\end{align}
Here $B_0$ is sufficiently large and $B>B_0$ is any fixed constant. For (18) tilt the distribution of $A$ by $e^{\eta A/h^2}$. Its generating factors are still geometric, with $\theta$ replaced by $\theta e^{2\eta/h^2}$. Each of the first three geometric variables has maximum atom $O(h^{-2})$. Use one atom bound and require each of the other two variables to be at most $t$. Undoing the tilt costs the bounded normalizer times $e^{-\eta t/h^2}$. For (19) keep the largest geometric variable free and require the remainder, including the deterministic minimum, to be at most $B_0 h^2$. This has probability at least $1/2$ by its mean. The free variable has mass at least $c_B/h^2$ at every required index up to $Bh^2$. These estimates also hold for the reversed last leg since edge weights are symmetric.

\textbf{An independent leg.} Cut the rectangle at the first index $i$ where $X_i=h$. Precisely two level edges cross between columns $i$ and $i+1$, at the two end steps of $Y$. Both belong to the spanning loop since it spans the cut and must cross an even positive number of times. After their removal there is a path on each side joining the two loose ends there. Its length is determined by the paths on that side and the entire $Y$, since the other components on that side are cycles. Assign one of the removed edges to each part. We have written $\ell=Z_1+Z_2$ with $Z_i\ge0$.

The first part is determined by the first leg of $X$ and $Y$. The second part is determined by the remainder of $X$ and $Y$ after translating the cut to zero. In the law conditioned to height $h$, the first leg, the portion between first and last maxima, and the reversed last leg are independent. Indeed the path weights factor over this unique decomposition, with the first and reversed last legs arbitrary first passages and the middle an arbitrary walk from $h$ to $h$ staying in $[1,h]$, possibly empty. Thus for each part $Z$ one can select a leg of $X$, of duration $A$, independent of $(Z,R,\tau_Y)$, where $R=\tau_X-A$. The conclusion also applies to the mark 1 and to the choice of $Y$ as the split coordinate.

Write $N=n+1$ for even $N$. For either mark $Z=\ell$ or $1$, set $d=\beta$ or $0$ respectively. Conditioning on the variables other than the free leg and using (17)--(18) gives
\[
 \E_h^{ab}[Z\1_{\{\max(\tau_X,\tau_Y)=N\}}]
 \le C h^{d-2}e^{-\eta N/h^2}\min\{1,((N+1)/h^2)^2\}.\tag{20}
\]
Here the superscript $ab$ still denotes phases. For example, in the case $\tau_X=N$, the exponential in (18) gives $e^{-\eta N/h^2} e^{\eta R/h^2}$. Sum the two parts and then bound the case $\tau_Y=N$ separately. Finitely many small heights can instead be bounded by $C e^{-cN}$ using (17) and a smaller $\eta$.

For a lower bound choose a fixed large $K$ such that restricting to $R+\tau_Y\le K h^2$ in each part retains at least half the total expectation, by (14) and (17). For mark 1 use (15). Whenever
\[
 (K+B_0+1)h^2\le N\le 2(K+B_0+1)h^2,
\]
we may set $\tau_X=N$ using (19) since $N-R\equiv h\bmod 2$ and $\tau_Y\le N$. The two parts can use different restrictions by linearity. This gives a lower bound $c h^{d-2}$ for the left side of (20).

By (1)--(2) the intensity of either mark at $D=n$ is consequently comparable to $N^{(d-5)/2}$. For the upper bound sum $h^{d-6}e^{-\eta N/h^2}$, grouping heights into dyadic intervals around $\sqrt N$. The lower bound uses order $\sqrt N$ consecutive heights in the displayed range. Dividing the marked intensity by the unmarked one gives $n^{\beta/2}$ up to constants. The marked intensity itself equals the probability at a fixed vertex. Summing over odd diameters greater than $n$ gives $n^{(\beta-3)/2}=n^{-\gamma}$ up to constants, as claimed. \hfill$\square$

\section{The exact-diameter argument in Lean}

The formal proof takes a different route from the height recurrence to the two exponents. We describe its local step, which avoids the tilted estimates of Sections~7 and~8. Write $H$ for the height of the excursion pair. We use two ways to specify a loop. In the first, it contains the origin. In the second, its bounding box has a prescribed lower left corner $y$. The latter specifies at most one loop by uniqueness of the excursions starting there. Write $P$ for the corresponding mass, allowing a missing loop in the second case. Put $s=\gamma$ for the first choice and $s=3/2$ for the second.

For large squares $k=L^2$, the estimates used in Lean are
\[
 P(D>16k,\,MH^2j\le k)\le C k^{-s}2^{-j},\qquad
 P(D>16k)\ge c k^{-s}.
\]
Here $M$ is a fixed positive integer and $j\ge0$ is an integer. The lower bound for a prescribed corner is needed only for $y=(1,1)$.

For the origin, the sharp height law and a displacement estimate give the diameter tail. Independent increments beyond a smaller box give the factor $2^{-j}$ for confinement to a strip of height of order $\sqrt{k/(Mj)}$ when $j>0$. For a fixed corner, split a long excursion at its first peak. Both the climb and the reflected return are passages in finite intervals. The deficit in the probability of successful passage falls by a factor of two in each block of $O(h^2)$ steps. The two axes together therefore give a bound $Ch^{-4}2^{-j}$ at height $h$. Enlarging $M$ by a factor of two leaves a further factor $2^{-\lfloor k/(Mh^2)\rfloor}$. This replaces $h^{-4}$ by $O((L+h)^{-4})$, whose sum is $O(L^{-3})$. For the lower bound take the $L$ disjoint choices of height $16i$ with $2L\le i<3L$. The probability that both climbs take more than $4i^2$ steps and both excursions return with this height is at least $c i^{-4}$.

For either specification, write $P_n(S)=P(D=n,H\in S)$. At fixed $h\ge10$ we have
\[
 e^{-256K}P_n(\{h\})\le 4P_m(\{h\})
 \quad(n\le m,\quad n\equiv m\bmod 2,\quad m-n\le Kh^2).
\]
Choose a longest axis and one of its two outer legs at a maximum, preserving the side that contains the marked vertex when required. Changing the free leg preserves the mark. At most four choices are needed. Given the choice, the extended pair determines the cut. A comparison of passage probabilities two steps apart gives the exponential factor.

For $n>16k$ put $S_i=\{h\ge1:\lfloor k/h^2\rfloor=i\}$. Compare $n$ with every $n+2r$ for $0\le r\le\lfloor k/(100(i+1))\rfloor$. Positive extensions occur only for $h\ge10$. Disjointness gives
\[
 e^{-512}kP_n(S_i)\le400(i+1)P(D>16k,H\in S_i).
\]
Summation using $j=\lfloor i/M\rfloor$ gives an upper bound $C k^{-s-1}$. For the reverse bound discard $MH^2J\le k$ and $D>16R^2k$ from $D>16k$. Taking $J,R$ sufficiently large leaves at least $c k^{-s}/2$. For $16R^2k\le n\le64R^2k$ odd, each remaining diameter can be compared forward to $n$ with a fixed $K$. There are at most $n$ such diameters. Taking $L=\lfloor\sqrt{n/(16R^2)}\rfloor$ covers all sufficiently large $n$.

Finally sum over the four corner parities. Each loop of length $\ell$ receives $\ell$ contributions of weight $1/\ell$. The average corner mass is therefore the intensity $I_n$ of diameter-$n$ loops. This gives $I_n\as n^{-5/2}$ and $\PP(D(C_0)=n)\as n^{-1-\gamma}$. Their ratio has exponent $3/2-\gamma=\delta$.

\section*{Verification and disclosure}
Lean~4.34.0 with Mathlib verifies Theorem~1 for the infinite product measure. All names below are in \texttt{Corner}. The final axiom report contains only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. This preprint has not been peer reviewed.

\begin{center}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}p{.46\linewidth}p{.49\linewidth}@{}}
\toprule
Lean theorem & What it proves\\
\midrule
\texttt{cylinder}, \texttt{finite\_loops} & Product law and simultaneous almost sure finiteness\\
\texttt{Loop.pair}, \texttt{Pair.spanning} & Excursion correspondence and unique spanning loop\\
\texttt{count\_intensity}, \texttt{count\_occupied} & Four-parity averaging with weights $1/\ell$ and $1$\\
\texttt{Mesh.exact\_deletion} & Exact deletion of the inner loops in (5)\\
\texttt{Mesh.origin\_recurrence} & Recurrence for four times the vertex height law\\
\texttt{nonvanishing}, \texttt{sharp\_height} & Exclusion of faster decay and $W_h\as h^{-1-\al}$\\
\texttt{diameter\_law} & Two-sided bounds on the diameter tail\\
\texttt{Duration.Cut.forward}, \texttt{Duration.spread} & Comparison at fixed height and summation over nearby diameters\\
\texttt{Duration.occupied\_law} & Exact diameter probability at the origin\\
\texttt{Duration.mass\_balance}, \texttt{Duration.intensity\_law} & Counting by inverse length and both bounds on $I_n$\\
\texttt{full}, \texttt{exponents} & Almost sure finiteness and both exponents in Theorem~1\\
\bottomrule
\end{tabular}
\end{center}

Lean uses a finite-scale obstruction in place of the Brownian argument and proves the intensity formulation of the theorem. The box-limit interpretation, the additional phase-wise asymptotic and the alternative estimates in Sections~7 and~8 are arguments on paper. The independent program \texttt{check.py} traces 1,343 excursion pairs with durations at most 12 and checks 224 duration and phase cases at $p=1/3$, $q=2/5$.

\smallskip
\noindent\textbf{Use of AI.} The author directed the research and takes responsibility for the content. Earlier project notes identified Pete's question and reported simulations for biased line labels. OpenAI Codex (GPT-6) developed the proofs, reviewed related work, drafted the text and wrote the Lean formalisation and verification code. The related-work review for version~1 missed \cite{he-height,he-drift}; a reading of the released paper by Claude Opus~5.5 (Anthropic) on 21 December 2026 found them, and Claude drafted version~2, which changes only the abstract, Section~1, this note, the date and the bibliography; the mathematical arguments are unchanged. For version~3, OpenAI Codex, checking version~2, noted that Pete had already treated the fair case and that He's results could no longer be verified; Claude checked both and revised the text.


\begin{thebibliography}{9}
\bibitem{pete} G. Pete, \href{https://arxiv.org/abs/math/0507457}{Corner percolation on $\mathbb Z^2$ and the square root of 17}, \emph{Ann. Probab.} \textbf{36} (2008), 1711--1747.
\bibitem{he-height} Z. He, \href{https://doi.org/10.5281/zenodo.25181279}{Exact-height corner contours: moments and alternating bias}, Zenodo, 14 December 2026, doi:10.5281/zenodo.25181279; removed by Zenodo on 18 December 2026.
\bibitem{he-drift} Z. He, \href{https://doi.org/10.5281/zenodo.25148003}{An exact bias identity and the near-critical density exponent in corner percolation}, Zenodo, 13 December 2026, doi:10.5281/zenodo.25148003; removed by Zenodo on 18 December 2026.
\bibitem{density} V. Jandhyala, \href{https://doi.org/10.5281/zenodo.24448300}{The loop density of biased random hitomezashi patterns}, 2026.
\end{thebibliography}
\end{document}